\documentclass[11pt]{article}

\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.04in,top=.87in,bottom=.93in,headheight=14pt]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr}
\definecolor{ink}{HTML}{214C65}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}

\hypersetup{pdftitle={An infrared criterion for guiding-center density noise in a Landau level},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dg}{\mathrm{d}\Gamma}
\newcommand{\bC}{\mathbb C}
\newcommand{\bR}{\mathbb R}
\newcommand{\bZ}{\mathbb Z}
\newcommand{\sone}{\mathcal S_1}
\newcommand{\Hh}{\mathcal H}
\newcommand{\one}{\mathbf 1}

\newcommand{\ph}{\varphi}
\DeclareMathOperator{\var}{Var}
\title{An infrared criterion for guiding-center\\density noise in a Landau level}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Consider fermions in one Landau level on expanding square tori, with a fixed number of identical internal flavors and an exact particle number at each size. The cost is a weighted sum of raw (uncentered) second moments of the nonzero guiding-center density modes. We minimize it over all states at that particle number, for a continuous nonnegative weight of compact support. The intensive thermodynamic lower limit of the minimum is positive exactly when the limiting filling per flux is not an integer and the weight is positive at zero. In all other cases the minimum tends to zero. The lower bound uses trace-norm approximation of a rank-one orbital projection by Lie expressions in low-momentum packets and a nuclear-norm transfer of those packets from the plane to the torus. For the converse, a strip of consecutive occupied orbitals concentrates its coherent density weight at momenta tending to zero. For one flavor a translation-averaged sequence whose cost tends to zero on a fixed symmetric open patch away from zero converges on every finite set of orbitals to the mixture of the empty and full states with the prescribed filling.
\end{abstract}

\section{What a disk of density modes detects}
Consider a torus at one-third filling. Occupy a third of its consecutive Landau-gauge orbitals and leave the rest empty. At every fixed physical annulus away from zero, the total cost per flux of these density modes tends to zero as the torus grows. The full disk of the same outer radius, with only the exact zero mode omitted, behaves quite differently. The same state costs $2/9$ in the limit, and \emph{no} sequence of states at this filling can drive the disk cost to zero. The two observations concern the same positive observable applied to different sets of modes. Their difference resides at momenta that are nonzero at every finite size and approach zero in physical units (Figure~\ref{fig:windows}).

Set the magnetic length equal to one. A square torus with $M$ flux quanta has area $2\pi M$, side $L=\sqrt{2\pi M}$ and momentum spacing $h=2\pi/L=\sqrt{2\pi/M}$. A reciprocal momentum is $q=h(a,b)$ with $(a,b)\in\bZ^2$. The orbital one-particle space is $\bC^M$. On its cyclic basis, with $j$ represented by any integer, fix the convention
\begin{equation}
 W_M(a,b)|j\rangle=e^{2\pi i a(j+b/2)/M}|j+b\bmod M\rangle .
 \label{eq:torus}
\end{equation}
There are $r\ge1$ identical internal flavors. Their orbital Weyl matrices are the same, and the unweighted guiding-center density is
\[
 \rho_q=\dg(W_M(a,b)\otimes I_r)
 \quad\text{on }\ \bigwedge\nolimits^N(\bC^M\otimes\bC^r).
\]
Here $\dg(A)=\sum_{ij}A_{ij}c_i^\dagger c_j$ and $\rho_{-q}=\rho_q^\dagger$. The Landau-orbit form factor is stripped off. We fix $r$ and take $0\le N\le rM$, allowing $N$ to depend on $M$. We do not assume a spin or flavor symmetry of the state.

For a continuous, compactly supported $w:\bR^2\to[0,\infty)$ define
\begin{equation}
 E^{(r)}_{M,N}[w]=\min_{\sigma}\frac{1}{M^2}
 \sum_{q\in h\bZ^2\setminus\{0\}} w(q)\Tr(\sigma\rho_q^\dagger\rho_q).
 \label{eq:cost}
\end{equation}
The minimum is over all density matrices on the indicated fixed-$N$ sector. Support is held fixed in physical units. Thus for large $M$ distinct grid points in this support have different Weyl characters modulo $M$. The same definition makes sense for the indicator of the disk $B_K=\{q:|q|<K\}$, $K>0$. The factor $1/M^2$ sums the structure factor $\langle\rho_q^\dagger\rho_q\rangle/M$ with cell weight $1/M=h^2/(2\pi)$. We neither normal order the product nor subtract the squared mean amplitude $|\Tr(\sigma\rho_q)|^2$ at each momentum.

\begin{theorem}[Infrared criterion]\label{th:main}
Fix $r<\infty$, $\nu\in[0,r]$ and $w$ as above. Then
\[
 \liminf_{\substack{M\to\infty\\ N/M\to\nu}} E^{(r)}_{M,N}[w]>0
 \quad\Longleftrightarrow\quad w(0)>0\ \ \text{and}\ \ \nu\notin\bZ .
\]
If either condition fails, $E^{(r)}_{M,N}[w]\to0$ along every sequence with $N/M\to\nu$. For every fixed $K>0$, the disk weight $\one_{B_K}$ likewise gives a positive lower limit at noninteger filling. No positive-branch limit or optimal constant is asserted.
\end{theorem}

The relevant filling is particles per flux, not particles per internal state. The theorem says, for example, that a two-flavor system at total filling one can be dark, although its filling divided by the number of flavors is one-half. The value $w(0)$ enters through continuity at zero, not through a contribution of the omitted mode.

\begin{figure}[tbp]
\centering
\includegraphics[width=.96\linewidth]{figures/stripe_windows.pdf}
\caption{Infrared coverage changes the cost of the same stripe at $N=M/3$. Each window has outer momentum radius $1.5$ in inverse magnetic-length units and omits $q=0$. The shrinking hole removes $|q|\le h M^{1/4}$; the fixed annulus retains $|q|>0.5$. Each marker sums \eqref{eq:stripe} over the entire two-dimensional window and divides by $M^2$. The horizontal line is the full-disk limit of this trial state, not an evaluation of the minimum.}\label{fig:windows}
\end{figure}

\paragraph{Why a fixed-size argument is insufficient.}
For one flavor use the shift $X=W_M(0,1)$ and clock $Z=W_M(1,0)$. They satisfy $ZX=\omega XZ$ with $\omega=e^{2\pi i/M}$. A vector killed by $\dg(X),\dg(X^\dagger),\dg(Z),\dg(Z^\dagger)$ is killed by the second quantizations of their one-body Lie algebra. Indeed $\dg$ preserves commutators. Since $(\operatorname{ad}_Z)^j X=(\omega-1)^j XZ^j$, $0\le j<M$, Fourier inversion produces the individual oriented cyclic nearest-neighbor matrix units. Successive commutators along simple paths give all off-diagonal units, and opposite units give diagonal differences. For $M\ge2$ the vector is therefore killed by every $n_i-n_j$. In an occupation basis only the all-empty and all-filled strings survive. Conversely both strings are annihilated by every traceless one-body generator after second quantization. A disk eventually contains the primitive modes, hence has positive cost in each intermediate finite sector. This calculation gives no size-uniform lower bound after normalization. A fixed annulus can likewise generate the primitive modes while its normalized minimum vanishes (Section~\ref{sec:stripe}).

\paragraph{Proof strategy.}
We instead localize the obstruction in a \emph{single orbital} chosen in the infinite plane. Its total occupation has integer spectrum and, after averaging over translations, has mean $N/M$. A noninteger mean forces noise on that orbital. To access it from the disk we first prove that the trace-norm closed Lie algebra of smooth Weyl packets on a disk contains the rank-one projection (Section~\ref{sec:lie}). Then we transfer one fixed approximating expression, with uniformly bounded trace norms, to all sufficiently large tori (Section~\ref{sec:trans}). Section~\ref{sec:lower} turns its commutator structure into a lower bound on the disk cost. The stripe computation supplies the other half of the criterion, and Section~\ref{sec:coex} identifies the local state compatible with a quiet open patch for one flavor.

\paragraph{Relation to previous results.}
The projected density algebra \cite{gmp} and its self-duality \cite{haldane} are known. Long-wavelength bounds for particular fluids \cite{kumar}, highest-weight conditions \cite{ctz} and unprojected density bounds \cite{onishi} differ from our fixed-number minimization. For spinless fermions the Gaussian sum rule \cite[Eq.~(19)]{gao} already gives $\nu(1-\nu)$ per flux after removing the number mode in the thermodynamic limit; discarding the Gaussian tail need not preserve a positive bound. Gao and Wang \cite{gaowang} bound energies for specified interactions. Here the lower bound holds for all canonical states at noninteger filling on every fixed disk, however small.

Aoyama et al.\ \cite[Eq.~(5.8)]{aoyama} give both stripe terms: occupied-to-empty transitions and coherent peaks with squared sinc amplitudes. Our converse adapts their formula to an exact-number cyclic strip whose period grows with the torus. Filled flavors \cite{yang} and phase separation \cite{simon} are known controls. Classical Fourier exclusion \cite{suto} lacks the noncommuting density algebra. Operator Wiener approximation \cite[Thm.~3.1]{flw} and spectral synthesis \cite[Thm.~2.2]{frr} characterize translation spans via Fourier--Weyl zeros; commutators, not translations alone, propagate frequencies outside our patch. The integer-count variance bound itself is classical \cite[Eq.~(1.4)]{costin}.

\section{What the Lie algebra of a patch contains}\label{sec:lie}
On $\Hh=L^2(\bR)$ write $R_x=Q$, $R_y=-P$, $P=-i\partial_x$, and $W(q)=e^{i(q_xR_x+q_yR_y)}$. With $q\wedge p=q_xp_y-q_yp_x$,
\begin{equation}
 W(q)W(p)=e^{iq\wedge p/2}W(q+p),\qquad
 [W(q),W(p)]=2i\sin(q\wedge p/2)W(q+p).
 \label{eq:gmp}
\end{equation}
For $\ph\in C_c^\infty(\bR^2)$ set
\begin{equation}
 T(\ph)=\frac1{2\pi}\int \ph(q)W(q)\,d^2q,\qquad
 K_\ph(x,y)=\frac1{2\pi}\int \ph(u,x-y)e^{iu(x+y)/2}\,du .
 \label{eq:kernel}
\end{equation}
The first integral is taken after application to each vector in $\Hh$, not in the operator norm or trace norm of the Weyl unitaries. Its integral kernel is the second expression. Partial Fourier transform and the invertible linear change of variables show that $K_\ph$ is Schwartz. Its Hermite coefficients decay rapidly, giving a nuclear expansion \cite[Props.~3.7--3.8]{keyl}. Integrating its diagonal gives $\Tr T(\ph)=\ph(0)$. The same formulas hold for Schwartz $\ph$. In particular, a rank-one map with two Schwartz vectors has a Weyl expansion with an integrable Schwartz coefficient, by applying the inverse kernel transform.

\begin{lemma}\label{lem:lie}
For a nonempty open $U=-U\subset\bR^2$, the trace-norm closed complex Lie algebra $\mathcal L_U$ generated by $T(C_c^\infty(U))$ equals $\sone(\Hh)$ if $0\in U$ and $\sone^0(\Hh)=\ker\Tr$ otherwise.
\end{lemma}
\begin{proof}
Conjugate reflection $\ph(q)\mapsto\overline{\ph(-q)}$ implements adjoints, so $\mathcal L_U$ is star-closed. For $q\in U$ take nonnegative unit-mass smooth mollifiers $g_\epsilon$ supported on shrinking balls about $q$ within $U$. The contractions $B_\epsilon=T(2\pi g_\epsilon)$ converge strongly to $W(q)$ and their adjoints converge strongly to $W(q)^\dagger$. We do not claim trace-norm convergence to a unitary. Instead for every fixed $A\in\sone$,
\[
 [B_\epsilon,A]\ \longrightarrow\ [W(q),A]\quad\text{in trace norm}.
\]
For $A=|u\rangle\langle v|$ this follows by convergence on $u$ and of the adjoints on $v$. Approximation by finite-rank sums and the uniform operator norms prove the general assertion.

Let $D$ consist of the $q$ such that $[W(q),\mathcal L_U]\subset\mathcal L_U$. We have $U\subset D$ by the preceding argument. The same strong-star argument shows $D$ is closed. By Jacobi's identity and \eqref{eq:gmp}, whenever $p,q\in D$ with $\sin(q\wedge p/2)\ne0$, we have $q+p\in D$. Take an open ball and its negative in $U$. For every sufficiently small nonzero $s$, the first ball and the translate by $s$ of that first ball overlap in an open set. Pick $q$ there and $p=s-q$ in the opposite ball. The linear functional $q\mapsto q\wedge s$ is nonconstant, so $q$ may be chosen to avoid $2\pi\bZ$. Thus $D$ contains a disk about zero (and $0\in D$ trivially). Repeating with a disk of radius $R$ reaches every nonzero $s$ with $|s|<2R$. Doubling the radius yields $D=\bR^2$.

For $A\in\mathcal L_U$, the map $q\mapsto[W(q),A]$ is trace-norm continuous and bounded in that norm by $2\|A\|_1$. For a rank-one $S$ with Schwartz vectors, integrate this map against its Weyl coefficient. The resulting integral exists in trace norm, is in the closed space $\mathcal L_U$, and equals $[S,A]$ by testing matrix elements in the Weyl expansion of $S$. Approximating the two vectors of a general rank-one $S$ by Schwartz vectors gives the same conclusion because $\|[S-S',A]\|_1\le2\|S-S'\|\|A\|_1$.

The kernel transform is injective. Star closure therefore gives a nonzero self-adjoint $A\in\mathcal L_U$, compact and nonscalar. Choose two orthogonal eigenvectors $u,v$ with distinct eigenvalues. Commuting $A$ with $|u\rangle\langle v|$ gives a nonzero multiple of that unit in $\mathcal L_U$. On any finite-dimensional subspace $F$ containing these vectors, $\mathcal L_U\cap\mathfrak{sl}(F)$, with operators extended by zero, is now a nonzero Lie ideal of $\mathfrak{sl}(F)$, since we have invariance under all rank-one commutators. Simplicity over $\bC$ yields all of $\mathfrak{sl}(F)$. Enlarge $F$ to include the range and co-range of any chosen traceless finite-rank operator. Such operators are dense in $\sone^0$: finite-dimensional compressions converge in trace norm, and their traces can be corrected with a fixed rank-one projection at a cost tending to zero. This proves the traceless inclusion. Every commutator has trace zero and the trace is continuous. The generators all have trace zero when $0\notin U$, and one has nonzero trace when $0\in U$. This completes both cases.
\end{proof}

\section{Transferring a finite witness in nuclear norm}\label{sec:trans}
Use centered integer representatives $-\lfloor M/2\rfloor\le j<\lceil M/2\rceil$, points $x_j=hj$, and cells of length $h$ centered at $x_j$. Let $J_M:\bC^M\to\Hh$ send $|j\rangle$ to $h^{-1/2}$ times its cell indicator. These are isometries and the cell projections $J_MJ_M^\dagger$ converge strongly to $I$, first on continuous compactly supported functions by cell averaging and then by density. The torus packet corresponding to \eqref{eq:kernel} is
\begin{equation}
 T_M(\ph)=\frac1M\sum_{a,b\in\bZ}\ph(ha,hb)W_M(a,b).
 \label{eq:sample}
\end{equation}
Once the support is inside $(-L/2,L/2)^2$, each residue class has at most one representative in the support. Since the trace of a Weyl matrix vanishes outside the zero class, $\Tr T_M(\ph)=\ph(0)$ for all such $M$.

\begin{lemma}[Trace-class transfer]\label{lem:transfer}
For $\ph\in C_c^\infty(\bR^2)$ we have
$\|J_MT_M(\ph)J_M^\dagger-T(\ph)\|_1\to0$.
The conclusion holds for any fixed finite expression in such packets formed by linear combinations, adjoints, products and commutators, with no constant identity term.
\end{lemma}
\begin{proof}
Compare $T_M(\ph)$ with the matrix $B_M$ with entries $hK_\ph(x_j,x_k)$. Fix $R$ such that $\ph(u,v)=0$ for $|v|>R$. Write
\[
 F_v(t)=\frac1{2\pi}\int\ph(u,v)e^{iut}\,du .
\]
Integration by parts gives $|F_v(t)|\le C_s(1+|t|)^{-s}$ uniformly in $v$ for every $s$. For the $(j,k)$ entry of $T_M$ only $b\equiv j-k\bmod M$ with $|hb|\le R$ can contribute, and there is at most one for large $M$. Put $v=hb$, $t=x_k+v/2$. By Poisson summation, with $h^2/(2\pi)=1/M$,
\[
 \frac1M\sum_a\ph(ha,v)e^{ihat}
       =h\sum_{n\in\bZ}F_v(t+nL).
\]
If $b=j-k$, then $t=(x_j+x_k)/2$ and the $n=0$ term equals $(B_M)_{jk}$. All other image arguments have magnitude at least $(|n|-1/2)L-O(h)$. If $b\ne j-k$, the displacement crosses the cyclic seam. In this case $|x_j-x_k|\ge L-R$, so $(B_M)_{jk}=0$ for large $M$. The point $t$ is within $O(R+h)$ of one of $\pm L/2$, and all images, including $n=0$, have large argument. Pairs with no eligible $b$ have zero in both matrices. Uniform summation of the rapid decay gives
\[
 \max_{j,k}|(T_M(\ph)-B_M)_{jk}|\le C_s' h L^{-s}
\]
for each fixed $s>1$. The trace norm of an $M$-square matrix is at most $\sqrt M$ times its Hilbert--Schmidt norm, hence at most $M^{3/2}$ times its largest entry magnitude. Taking $s>2$ gives $\|T_M(\ph)-B_M\|_1\to0$.

For the second comparison let $f_n$ be the normalized Hermite functions and write the Schwartz kernel as $\sum_{m,n}k_{mn} f_m(x)\overline{f_n(y)}$. All polynomial moments of $|k_{mn}|$ are summable, for example by applying arbitrary powers of the two harmonic oscillators to the kernel. Set $u_{n,M}(j)=\sqrt h f_n(x_j)$. Each $J_Mu_{n,M}$ converges to $f_n$ in $L^2$. Indeed the squared error of cell sampling on the union of the cells is at most $h^2\|f_n'\|_2^2$ by Cauchy--Schwarz, and the omitted tail tends to zero. Uniformly for $h\le1$,
\[
 \|u_{n,M}\|^2=h\sum_j|f_n(x_j)|^2
 \le 2\|f_n\|_2^2+2h^2\|f_n'\|_2^2\le C(1+n).
\]
Here the first bound follows by comparison on each cell and the last from the oscillator energy. Thus the nuclear norms of the rank-one terms in
$B_M=\sum_{m,n}k_{mn}|u_{m,M}\rangle\langle u_{n,M}|$
have a summable majorant independent of $M$. Termwise nuclear convergence and dominated convergence give
$\|J_MB_MJ_M^\dagger-T(\ph)\|_1\to0$.
This step is needed even though both kernels are smooth. Hilbert--Schmidt convergence alone is not sufficient for the application. Finally,
$(J_MA_MJ_M^\dagger)(J_MB_MJ_M^\dagger)=J_MA_MB_MJ_M^\dagger$,
and a trace-norm convergent sequence has bounded operator norm. The trace ideal inequality and induction prove the assertion for fixed expressions.
\end{proof}

Figure~\ref{fig:packets} illustrates the transfer for one radial packet at two support radii. The relevant comparison is of trace norms, not only traces: the packet's trace is one at each size, while its trace norm varies with $M$.

\begin{figure}[tbp]
\centering
\includegraphics[width=.98\linewidth]{figures/packet_norms.pdf}
\caption{A compact packet on the torus and plane. In $|q|<K$ the symbol is $\exp[1-(1-|q|^2/K^2)^{-1}]$, and it is zero outside. $P$ projects onto the oscillator ground state and $P_M$ onto its normalized torus sample. The dashed lines estimate the plane norms $\|T\|_1$ (left) and $\|T-P\|_1$ (right) using 600 quadrature nodes and 3,000 Hermite coefficients; no error bound is implied. The plotted bump is not the finite Lie expression that approximates $P$. Neither panel measures the norm of the embedded torus-minus-plane difference.}\label{fig:packets}
\end{figure}

\section{A positive disk floor at noninteger filling}\label{sec:lower}
For any trial state average its translates by the unitaries
$\Gamma(W_M(c,d)\otimes I_r)$ over the $M^2$ Weyl classes $(c,d)$, where $\Gamma$ on this sector denotes the exterior-power representation. The projective phases disappear from conjugation. The density operators are instead the additive generators $\dg$. They transform by the Weyl characters, leaving each $\rho_q^\dagger\rho_q$ invariant. We can therefore replace the state by its average, even for a weight without rotational or reflection symmetry. In that average the one-body density matrix, traced over flavor, is $\nu_M I_M$ with $\nu_M=N/M$: it commutes with the irreducible clock and shift and has trace $N$. The correlation $\langle\rho_p^\dagger\rho_q\rangle$ is zero for different characters.

For a one-body matrix $A$ on the orbital space put
\[
 D_M(A)=\dg(A\otimes I_r)-\nu_M\Tr(A)I,\qquad
 s_M(A)=\langle D_M(A)^\dagger D_M(A)\rangle^{1/2}.
\]
The singular value expansion and $\|c^\dagger(u)c(v)\|\le\|u\|\|v\|$ imply $\|\dg(B)\|\le\|B\|_1$. This estimate is independent of particle number and dimension. It also defines $\dg$ on the plane trace class by norm continuation in the CAR algebra. On the torus $\|D_M(A)\|\le 2r\|A\|_1$. The CAR commutator identity and the zero trace of a one-body commutator give
\[
 [D_M(A),D_M(B)]=D_M([A,B]).
\]
Let $e_M$ be the disk cost of the averaged state at radius $K$, not necessarily its minimal cost. If $\operatorname{supp}\ph\subset B_K$, fixed particle number gives $D_M(I)=0$ on this sector. The $q=0$ summand in $\dg(T_M(\ph)\otimes I_r)$ cancels its trace centering exactly. By orthogonality of distinct nonzero characters, for all sufficiently large $M$,
\begin{equation}
 s_M(T_M(\ph))^2
  =\frac1{M^2}\sum_{q\ne0}|\ph(q)|^2\langle\rho_q^\dagger\rho_q\rangle
  \le\|\ph\|_\infty^2 e_M .
 \label{eq:leaf}
\end{equation}
In the Hilbert--Schmidt representation of the averaged state $\bar\sigma$, $s_M(A)=\|D_M(A)\bar\sigma^{1/2}\|_2$. Consequently
\begin{equation}
 s_M([A,B])\le2r\big(\|A\|_1s_M(B)+\|B\|_1s_M(A)\big).
 \label{eq:commcost}
\end{equation}
Choose a finite Lie expression $A$ in packets from $B_K$ and denote by $A_M$ the same expression in their torus counterparts. Lemma~\ref{lem:transfer} bounds the trace norm of every fixed subexpression uniformly in all sufficiently large $M$. Induction from \eqref{eq:leaf} and \eqref{eq:commcost}, using triangle inequalities for the linear operations, yields a finite $C_A$ independent of $M,N$ and the state with
\begin{equation}
 s_M(A_M)\le C_A\sqrt{e_M}.
 \label{eq:expression}
\end{equation}

Choose a normalized Schwartz function $f$, let $P=|f\rangle\langle f|$, and let $P_M$ project onto the normalized sampled vector $\sqrt h f(x_j)$, well-defined for large $M$. Then $J_MP_MJ_M^\dagger\to P$ in trace norm by the cell argument above. Since the disk contains zero, Lemma~\ref{lem:lie} supplies for every $\delta>0$ a \emph{fixed} finite expression $A$ with $\|A-P\|_1<\delta$. We choose $A$ before varying $M$ and infer $\|A_M-P_M\|_1\le\delta+o(1)$ from Lemma~\ref{lem:transfer}. An open patch yielding only traceless approximants would not suffice.

The local occupation $Q_M=\dg(P_M\otimes I_r)$ is a sum of $r$ commuting projections. Its spectrum lies in $\{0,\ldots,r\}$ and its averaged mean is $\nu_M$. For $k_M=\lfloor\nu_M\rfloor$ the product $(Q_M-k_M)(Q_M-k_M-1)$ is positive. Taking its expectation and collecting mean terms gives
\[
 s_M(P_M)^2=\var(Q_M)\ge f_M(1-f_M),\qquad f_M=\nu_M-k_M .
\]
For $r=1$ this is an equality. Combining the estimates gives
\[
 \sqrt{f_M(1-f_M)}
 \le C_A \sqrt{e_M} + 2r\delta+o(1).
\]
If $\nu\notin\bZ$, $f_M\to f_*=\nu-\lfloor\nu\rfloor\in(0,1)$. Choose $2r\delta<\sqrt{f_*(1-f_*)}$. With $C_A>0$ enlarged if necessary, this gives $\liminf e_M\ge(\sqrt{f_*(1-f_*)}-2r\delta)^2/C_A^2>0$. The same $A$ and $C_A$ work for all state and size sequences approaching that filling, including the minimizers. The same choice can be made uniformly on a compact filling set away from integers. If $w(0)>0$, there are $K,c>0$ with $w\ge c$ on $B_K$. Comparison with $c\one_{B_K}$ proves the positive implication in Theorem~\ref{th:main}. The proof gives no useful control on $C_A$ as $K$ shrinks.

\section{Stripe states and the converse}\label{sec:stripe}
For one flavor take the Slater state with projection $P_I$ onto the cyclic interval $I=\{0,\ldots,m-1\}$. For any one-body unitary $W$, Wick contraction gives
\[
 \langle\dg(W)^\dagger\dg(W)\rangle
 =|\Tr(P_IW)|^2+\Tr(P_IW^\dagger(1-P_I)W).
\]
The first term is the squared mean density amplitude of the unaveraged stripe; the second counts occupied-to-empty transitions. Translation averaging removes that mean at every nonidentity character but leaves the \emph{sum} of the two terms unchanged. Fix a disk containing the support of $w$. For all nonzero $h(a,b)$ in this disk at large $M$, \eqref{eq:torus} gives the exact expression
\begin{equation}
 \langle\rho_q^\dagger\rho_q\rangle=
 \one_{\{b=0\}}|D_m(a)|^2 +m-|I\cap(I+b)|,\qquad
 D_m(a)=\sum_{j=0}^{m-1} e^{2\pi iaj/M}.
 \label{eq:stripe}
\end{equation}
The restriction to fixed support excludes nonzero copies of the identity character and replaces $b\equiv0\bmod M$ by $b=0$. For each unit shift at most one site leaves a cyclic interval. Hence $m-|I\cap(I+b)|\le |b|$, even when $m/M$ approaches zero or one. If $m/M$ stays in a compact subinterval of $(0,1)$ and $|b|=O(\sqrt M)$, the bound is an equality for large $M$. At fixed outer radius $K$, there are $O_K(M)$ grid points and $|b|\le K/h$. The connected part of the normalized cost is thus $O_K(\|w\|_\infty M^{-1/2})$. In a full disk at a fixed fractional filling its leading value is $4K^3/[3(2\pi)^{3/2}\sqrt M]$, by the Riemann sum for $|y|$ over the unit disk.

For the coherent term in a fixed disk we have $0<|a|<M/2$ eventually, so
\begin{equation}
 \frac{|D_m(a)|^2}{M^2}
 =\frac{\sin^2(\pi ma/M)}{M^2\sin^2(\pi a/M)}
 \le\frac1{4a^2}.
 \label{eq:summable}
\end{equation}
Suppose $m/M\to t\in[0,1]$. For each fixed $a\ne0$, $w(ha,0)\to w(0)$, and the normalized coherent mass tends to $\sin^2(\pi at)/(\pi a)^2$. Extending summands by zero outside the support and using \eqref{eq:summable} gives a weighted coherent limit
\begin{equation}
 w(0)\sum_{a\in\bZ\setminus\{0\}}\frac{\sin^2(\pi at)}{\pi^2a^2}
 =w(0)t(1-t).
 \label{eq:atom}
\end{equation}
Here Parseval applied to $\one_{[0,t)}$ on the unit circle gives $t$ for the full sum including its zeroth coefficient $t^2$. The same computation with a fixed sharp disk in place of $w$ gives the unweighted limit $t(1-t)$. Thus \eqref{eq:atom} evaluates this trial state, not the minimum on the positive branch.

To finish Theorem~\ref{th:main}, write $N=k_MM+m_M$ with $0\le m_M<M$. Fill $k_M$ entire flavors and, if $m_M>0$, place that many particles in a stripe of the next flavor. At all nonzero momenta in the bounded support at large $M$, filled flavors are dark: acting on their fully occupied sector, $\dg(W_M)$ is the trace of the traceless mode. Empty flavors likewise contribute nothing, so \eqref{eq:stripe} is the entire trial cost. For noninteger $\nu$, $m_M/M\to\nu-\lfloor\nu\rfloor$ and \eqref{eq:atom} vanishes whenever $w(0)=0$. At integer $\nu$ the remainder fractions may alternate between values close to zero and one. Each subsequential limit of the fractions belongs to $\{0,1\}$ and hence gives zero in \eqref{eq:atom}, regardless of $w(0)$. The connected estimate is uniform in the remainder. This covers both endpoints, including a completely filled system, and proves convergence of the minimum by nonnegativity. At $N=kM$, the appropriate filled-flavor state is already dark at every nonidentity character.

\paragraph{Removing low grid shells.}
In the one-flavor stripe at fixed $0<t<1$, keep only the annulus $r_M<\sqrt{a^2+b^2}<K/h$. By \eqref{eq:summable} its coherent contribution is at most $1/[2(r_M-1)]$ for $r_M\ge2$, by summing $1/(4a^2)$ over both signs of $a$ along $b=0$. Its connected part remains $O_K(M^{-1/2})$. If $r_M\to\infty$ with $r_M=o(\sqrt M)$, the erased disk has vanishing physical radius and vanishing relative area, yet the retained cost tends to zero. Removing a fixed physical inner disk also makes the retained cost tend to zero. For comparison, a fixed open physical annulus eventually contains a pair of neighboring grid points in each coordinate direction with both coordinates nonzero modulo $M$. Commuting one mode with the negative of its neighbor gives the corresponding primitive mode with nonzero coefficient by the Weyl relation (the integer cross product is the transverse coordinate up to sign, not a multiple of $M$). Both signs are present. The finite argument of Section~1 therefore still excludes an exact fractional-filling zero state there. The deletion estimate makes no assertion about deleting a bounded number of grid modes.

For example, evaluating the exact stripe formula at one-third filling and $K=1.5$ gives full-disk costs $0.22927936$ and $0.22243205$ at $M=300$ and $307200$, respectively. For the same stripe and sizes, retaining only the fixed physical annulus $0.5<|q|<1.5$ gives $0.03871325$ and $0.00110349$. These numbers describe a trial state, rounded to eight decimal places, not lower estimates for the minimization.

As another consequence, in the stripe with weight $|q|^\alpha$ on $B_K$, $\alpha>0$, the coherent term is bounded by a constant times $h^\alpha\sum_{1\le a<K/h}a^{\alpha-2}$. Adding the connected bound gives $O(M^{-\alpha/2})$ for $0<\alpha<1$, $O(M^{-1/2}\log M)$ for $\alpha=1$, and $O(M^{-1/2})$ for $\alpha>1$. Continuous tapering at the outer edge obeys the same upper estimates. These rates are not claimed optimal.

Figure~\ref{fig:weighted} shows the corresponding exact stripe sums for three weights that vanish at zero.
\begin{figure}[tbp]
\centering
\includegraphics[width=.96\linewidth]{figures/weighted_stripes.pdf}
\caption{Suppressing long wavelengths without deleting any nonzero disk mode. Each curve uses $w(q)=|q|^\alpha\one_{\{|q|<1.5\}}$, with $N=M/3$. The points give the coherent plus connected stripe cost from \eqref{eq:stripe}; the connecting lines are visual guides, not fitted exponents or optimal rates.}\label{fig:weighted}
\end{figure}

\section{The local meaning of a quiet patch}\label{sec:coex}
In this section $r=1$. The ambient plane algebra is the CAR algebra over $L^2(\bR)$, and $\dg(A)$ is its bounded observable for $A\in\sone$. Write $\omega_0,\omega_1$ for the empty and full states. The latter is an algebraic state, not a completely filled vector in vacuum Fock space.

\begin{proposition}\label{prop:quiet}
Let $U=-U$ be a nonempty open subset of momentum space with $0\notin U$. If a gauge-invariant CAR state $\omega$ satisfies
\[
 \omega\big(\dg(T(\ph))^\dagger\dg(T(\ph))\big)=0
 \qquad(\ph\in C_c^\infty(U)),
\]
then $\omega=(1-t)\omega_0+t\omega_1$ for some $0\le t\le1$. Every such mixture satisfies this condition.
\end{proposition}
\begin{proof}
The hypothesis means that $\dg(T(\ph))$ annihilates the vector representing $\omega$ in its GNS representation. The one-body trace-class operators whose second quantizations annihilate this vector form a trace-norm closed linear space, by $\|\dg(A)\|\le\|A\|_1$. They are closed under commutators. Lemma~\ref{lem:lie} places all traceless trace-class operators in this space. For any orthogonal pair of orbitals $i,j$, the expectation of $(n_i-n_j)^2$ is therefore zero. On a finite set in an orthonormal basis this is a commuting family of positive constraints. The reduced state is supported on the simultaneous kernel, spanned by the completely empty and completely full strings. Gauge invariance kills the off-diagonal matrix element between them, since they have different particle numbers. Consistency on nested finite sets fixes the same weight $t$ and determines the state on the norm-dense local algebra. Conversely $\dg(A)$ acts on the two extremal states with sharp values $0$ and $\Tr A$ respectively, first for finite matrices and by trace-norm approximation in general. Thus the mixture is quiet on traceless packets and, writing $B=\dg(A)$, its quadratic variance $\omega(B^\dagger B)-|\omega(B)|^2$ equals $t(1-t)|\Tr A|^2$ for any $A\in\sone$.
\end{proof}

\begin{corollary}\label{cor:quiet}
For each $M$ take a translation-averaged one-flavor state $\sigma_M$ with exact particle number $N$ and $N/M\to\nu$. If, for a fixed nonempty bounded symmetric open $U$ with $0\notin U$,
\[
 M^{-2}\sum_{q\in h\bZ^2\cap U}\Tr(\sigma_M\rho_q^\dagger\rho_q)\longrightarrow 0,
\]
then the reduced states on each fixed finite-dimensional plane orbital space converge to the restriction of $(1-\nu)\omega_0+\nu\omega_1$ under the embedding below. The same conclusion holds if the cost \emph{of these states} tends to zero for a nonzero continuous compactly supported $w\ge0$ with $w(0)=0$.
\end{corollary}
\begin{proof}
Extend the states to the plane by the isometry $J_M$ and the empty state on its orthogonal complement. This is the usual gauge-invariant extension, equivalently the vacuum extension in exterior Fock space. The plane one-body density is then $\nu_M J_MJ_M^\dagger$, which converges strongly to $\nu I$. For smooth packets supported compactly inside the patch the zero-trace version of \eqref{eq:leaf} shows that their squared norms on the state vector tend to zero. Lemma~\ref{lem:transfer} and the contraction of $\dg$ in trace norm replace each embedded packet by its fixed plane counterpart in the quadratic expectation. The CAR algebra over a separable space is separable, so subsequential weak-star limits exist. Every limit is gauge invariant, has one-body density $\nu I$, and is quiet on the patch. Proposition~\ref{prop:quiet} identifies it uniquely with the stated mixture. Uniqueness gives convergence of expectations on each finite orbital algebra, hence trace-norm convergence of its reduced density matrices by finite dimensionality.

For the weighted statement, choose a bounded open ball away from zero on which $w$ is bounded below by a positive constant. It need not have a reflected counterpart where $w>0$. But $[\rho_q,\rho_{-q}]=0$ because $[W_M,W_M^\dagger]=0$. Thus the raw costs at $q$ and $-q$ are identical on each state. The union of the ball and its negative is quiet and the first assertion applies.
\end{proof}
The limiting mixture need not reflect a unique domain geometry. Its centered covariance on Weyl packets is supported at zero since $\Tr T(\ph)=\ph(0)$. There is no contradiction with fixed number at each finite size: the stripe puts the coherent weight at nonzero momenta approaching the origin, not at the exact finite-volume number mode.

\section{Scope of the criterion}
Equation \eqref{eq:cost} gives the ground energy \emph{per flux in the fixed-$N$ sector} of $H=M^{-1}\sum_{q\ne0}w(q)\rho_q^\dagger\rho_q$. A positive lower limit is neither an excitation gap nor a pointwise lower bound on the structure factor. No Hall response, incompressibility or small-$K$ exponent follows. Replacing the weight of the omitted zero mode alone changes none of the sums. Continuity at zero fixes how the sampled nonzero modes are weighted. A grand-canonical mixture of the empty and full level can have fractional \emph{mean} filling yet zero cost at every nonidentity Weyl character. This covers every nonzero mode in the fixed support for sufficiently large $M$, but not finite-torus aliases of the identity. Without sharp number the centered packet in \eqref{eq:leaf} retains a zero-character contribution $|\ph(0)|^2\var(\hat N)/M^2$ in the translation average. Subtracting the coherent stripe density before averaging would change the functional as well.

The tori expand in both directions at fixed magnetic length. All flavors have exactly the same guiding-center dynamics. Opposite chiralities, differing flavor form factors, a growing flavor dimension, thin tori and general Chern bands are outside the statement. In particular a classification of exactly closed projected density algebras \cite{wang} cannot supply the nuclear-norm transfer or translation average required here.

\clearpage
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.

Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}